\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=5.92in,textheight=8.42in,centering,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor}
\definecolor{sea}{RGB}{17,75,89}
\usepackage[unicode,colorlinks,allcolors=sea,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The sharp coefficient bound for the hemisphere in the injective hull of the circle},pdfauthor={David Ganz}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\Def}{\mathcal D}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\title{\vspace{-2.6em}\Large\bfseries\color{sea}The sharp coefficient bound for the hemisphere\\in the injective hull of the circle}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\vspace{-2.5em}
\begin{abstract}
We prove that the integral of the coefficients of Z\"ust's two-form on the injective hull of the circle is at most $\pi^2/2$, with equality precisely on the open hemisphere. This answers Question 2 in Section 5 of his paper. The deficit equals $\pi^2/8$ times the squared Hardy norm of the mixed terms of a holomorphic function on the bidisk. One row and one column of its coefficient array control the squared distance from the cosine of the profile to a first harmonic. We also compute the second variation at the pole. The estimate concerns the scalar coefficients of the form and does not imply the sharp comass bound by absolute values alone.
\end{abstract}

\section{The coefficient problem}

Take the circle $\T=\R/(2\pi\mathbb Z)$ with arc length distance. A point of its injective hull can be described by the distances it assigns to boundary points. In the description of Z\"ust \cite[Proposition 2.7]{Z}, the points off the boundary are exactly the $1$-Lipschitz functions $f\colon\T\to(0,\pi)$ such that
\begin{equation}\label{anti}
 f(s+\pi)=\pi-f(s).
\end{equation}
We call these functions profiles. For $s-t\notin\pi\mathbb Z$, put $c=\cos(s-t)$ and $u_s=\cos f(s)$. The coefficient in \cite[(1.1)]{Z} is
\begin{equation}\label{kernel}
 p_f(s,t)=\frac{1-c^2-u_s^2-u_t^2+2c\,u_su_t}
 {(1-c^2)(1-u_s^2)(1-u_t^2)}.
\end{equation}
Write $dm(s)=ds/(2\pi)$ and use this probability measure for circle norms. Define
\[
 I(f)=\int_0^\pi\int_s^\pi p_f(s,t)\,dt\,ds,
 \qquad \Def(f)=\frac{\pi^2}{2}-I(f).
\]
The integral uses unnormalized Lebesgue measure on the triangle.

\begin{theorem}\label{main}
Every profile satisfies $I(f)\le\pi^2/2$. Equality holds exactly when
\begin{equation}\label{harmonic}
 \cos f(s)=A\cos s+B\sin s,\qquad A^2+B^2<1.
\end{equation}
Moreover,
\begin{equation}\label{dist}
 \Def(f)\ \ge\ \pi^2
 \inf_{A^2+B^2<1}\int_\T |u_s-A\cos s-B\sin s|^2\,dm(s).
\end{equation}
\end{theorem}

Indeed, the spherical distance from $(A,B,\sqrt{1-A^2-B^2})$ to $(\cos s,\sin s,0)$ has cosine as in \eqref{harmonic}. These profiles are $1$-Lipschitz by the triangle inequality. The equality statement therefore identifies precisely the open hemisphere, as asked in \cite[\S5, Question 2]{Z}. We give an exact expression for $\Def$ in Theorem~\ref{identity}. The constant in \eqref{dist} is a consequence of that identity. We do not assert that it is optimal.

\subsection*{Where this estimate enters}
The filling problem of Gromov \cite{G} asks for a sharp area bound for surfaces spanning the intrinsic circle without shortening boundary distances. Classical results include the disk argument using Pu's inequality \cite{Pu,G} and the genus-one theorem of Bangert, Croke, Ivanov and Katz \cite{BCIK}. Ivanov treated Finsler disks \cite{Iv}. The injective hull, originating in the work of Isbell \cite{Is} and developed also as the tight span by Dress \cite{Dr}, gives a common ambient space in which to compare fillings. Z\"ust's approach uses metric currents \cite{AK} and a two-form motivated by the calibration of planes in normed spaces \cite{BI,Z}.

There is a concrete distinction between the coefficient problem and evaluating the form on a tangent plane. For a measurable pair $\gamma=(v,w)$ on $[0,\pi)$ with $|\gamma|\le 1$, the determinant of $\gamma(s),\gamma(t)$ has absolute value at most one. By the nonnegativity proved below, Theorem~\ref{main} gives
\[
 \left|\frac1\pi\int_0^\pi\int_s^\pi p_f(s,t)
       \det(\gamma(s),\gamma(t))\,dt\,ds\right|
 \le \frac{I(f)}{\pi}\le\frac\pi2 .
\]
At the pole $p_f=1$ and $\gamma(s)=(\cos s,\sin s)$ gives value one. Discarding the determinant has already lost information at this profile. Obtaining the sharp comass bound requires additional control of the tangent vectors.

Recent approaches to area include discrete fillings \cite{BW}, Fourier coefficients of boundary distances \cite{CLZ}, polyhedral calibrations \cite{ZP}, finite certificates and coarea \cite{Ta,El}, and constraints on holomorphic moments of level measures \cite{CLZH}. Andiles \cite{An} proves local minimality in arbitrary genus under an energy hypothesis. The complex variable used here comes instead from factoring one scalar function on the boundary. No filling, choice of its topology or limiting sequence of surfaces enters the proof.

\section{A bounded difference quotient}
Let $\E$ denote integration against $m$ or $m\otimes m$, according to the number of variables. The kernel is symmetric and $\pi$-periodic separately in each argument by \eqref{anti}. To see its sign, set $\delta=d_\T(s,t)$. Lipschitz continuity at $t$ and its antipode gives
\[
 |f(s)-f(t)|\le\delta\le\min\{f(s)+f(t),\,2\pi-f(s)-f(t)\}.
\]
Consequently $\cos(f(s)+f(t))\le c\le\cos(f(s)-f(t))$. The numerator of \eqref{kernel} is the product of the differences between $c$ and these two endpoints, taken with positive signs.

Put
\[
 x_s=\log\frac{1+u_s}{1-u_s},\qquad
 C_s=\cosh x_s,\qquad S_s=\sinh x_s,\qquad L=\E C_s .
\]
The range of $f$ is compact in $(0,\pi)$, so $x$ is Lipschitz. By \eqref{anti}, $x_{s+\pi}=-x_s$, whence $\E e^{x_s}=\E e^{-x_s}=L$. Define
\[
 Q(s,t)=(\cosh(x_s-x_t)-1)\cot^2((s-t)/2).
\]
This expression is bounded off the diagonal, uniformly for a fixed $f$, because the first factor vanishes quadratically in the distance there.

\begin{lemma}\label{real}
The kernel $p_f$ has finite supremum over the entire domain of \eqref{kernel}. We have
\[
 I(f)=\tfrac{\pi^2}{2}\E p_f,\qquad
 4\E p_f=2+2L-\E Q .
\]
\end{lemma}
\begin{proof}
The identities $(1-u_s^2)^{-1}=(1+C_s)/2$ and $u_s/(1-u_s^2)=S_s/2$ yield
\[
 4p_f=(1+C_s)(1+C_t)-2\,\frac{C_s C_t-1-c S_s S_t}{1-c^2}.
\]
On the other hand the average of $Q(s,t)$ and $Q(s,t+\pi)$ equals
\[
 \frac{(1+c^2)(C_s C_t-1)-2c S_s S_t}{1-c^2}.
\]
Adding gives $2+C_s+C_t$. This proves boundedness at both exceptional diagonals and gives the mean formula by translation invariance. Symmetry halves the square $[0,\pi]^2$, whose mean equals the mean on $\T^2$ by periodicity.
\end{proof}

\section{An exact norm identity}
Use $\widehat x(j)=\int_\T x_s e^{-ijs}\,dm(s)$. With $\D$ the open unit disk set
\[
 F(z)=\exp\left(\sum_{j\ge1}\widehat x(j)z^j\right).
\]
This is the normalized outer factor for the weight $e^x$ in the usual Hardy space terminology \cite{Dur}. We verify the properties needed here. Parseval for $x'\in L^2$ and Cauchy--Schwarz show $\sum_{j\ge1}|\widehat x(j)|<\infty$. Hence $F$ and its reciprocal are continuous on the closed disk and holomorphic in $\D$. The reality, zero mean and odd-frequency support of $x$ give
\begin{equation}\label{outer}
 F(0)=1,\qquad |F(e^{is})|^2=e^{x_s},\qquad F(-z)=1/F(z).
\end{equation}
For $z,w\in\D$ put
\[
 U(z,w)=\frac{z+w}{z-w}\left(\frac{F(z)}{F(w)}-1\right),
 \qquad H(z,w)=U(z,w)-F(z)+\frac1{F(w)}.
\]
The divided difference extends holomorphically across $z=w$, as follows by integrating $F'$ along the line segment. We use the same formulas on the distinguished boundary $|z|=|w|=1$ off the diagonal.

\begin{theorem}\label{identity}
The boundary values of $H$ belong to $L^2(m\otimes m)$. If $H(z,w)=\sum h_{jk}z^jw^k$, then
\begin{equation}\label{def}
 \Def(f)=\frac{\pi^2}{8}\norm{H}_2^2
        =\frac{\pi^2}{8}\sum_{j,k\ge1}|h_{jk}|^2 .
\end{equation}
\end{theorem}
\begin{proof}
Fix $\theta\notin 2\pi\mathbb Z$. The mean over $t$ of
$F(e^{i\theta}e^{it})/F(e^{it})$ is one by the mean value property. Its squared modulus is $\exp(x_{t+\theta}-x_t)$. Therefore
\[
 \int_\T |U(e^{i(t+\theta)},e^{it})|^2\,dm(t)
 =\cot^2(\theta/2)\int_\T (e^{x_{t+\theta}-x_t}-1)\,dm(t).
\]
Average this equality for $\theta$ and $-\theta$ first. Changing variables in the second integral then replaces the exponential by the hyperbolic cosine. Integration in $\theta$ and Tonelli's theorem give
\begin{equation}\label{normu}
 \norm{U}_2^2=\E Q<\infty .
\end{equation}
This order avoids integrating the unsymmetrized signed expression across the diagonal.

We detail the passage to the Hardy norm on the bidisk \cite{Rud}. For fixed distinct unit $z,w$, the function $\xi\mapsto U(\xi z,\xi w)$ is continuous for $|\xi|\le1$ and holomorphic inside. Its circle coefficient at $l$ vanishes for $l<0$ and for $l\ge0$ is the homogeneous Taylor polynomial of total degree $l$ evaluated at $(z,w)$. On the other hand, by \eqref{normu} and Fubini, integrating against $\xi^{-l}$ over this common rotation projects the boundary function onto the Fourier modes with $j+k=l$. This follows first for trigonometric polynomials and then by $L^2$ continuity. These projections exhaust all modes. Thus the boundary coefficients are precisely the Taylor coefficients, with no negative indices in either variable.

The constant term of $U$ is zero. Its two axis series are
\[
 U(z,0)=F(z)-1,\qquad U(0,w)=1-1/F(w).
\]
Both have squared norm $L-1$ by \eqref{outer}. They are mutually orthogonal and orthogonal to the remaining terms, which form $H$. Consequently
\[
 \E Q=2(L-1)+\norm{H}_2^2,\qquad
 \E p_f=1-\tfrac14\norm{H}_2^2
\]
by Lemma~\ref{real}. This proves \eqref{def}.
\end{proof}

\section{Rigidity and stability}
Set $a=F'(0)/2$ and define the residual
\[
 R(z)=(1-az)F(z)-(1+az).
\]
Differentiation in the second variable at zero gives
\[
 H_w(z,0)=2\,\frac{F(z)-1}{z}-2a(F(z)+1)=\frac{2R(z)}{z}.
\]
The symmetry $H(z,w)=-H(-w,-z)$ follows from \eqref{outer}. Thus $h_{11}=0$ and the two coefficient sets with $j=1$ or $k=1$ contribute equally, without a common nonzero term. It follows that
\begin{equation}\label{resid}
 \norm{H}_2^2\ge 8\norm{R}_2^2.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{main}]
The inequality follows from \eqref{def}. Equality forces $R=0$, hence $F=(1+az)/(1-az)$. Since $F$ is bounded on the disk, $|a|<1$. Taking boundary moduli yields
\[
 u_s=\frac{|F(e^{is})|^2-1}{|F(e^{is})|^2+1}
     =\frac{2\operatorname{Re}(a e^{is})}{1+|a|^2}=:v_s.
\]
Conversely every profile in \eqref{harmonic} occurs this way since $2r/(1+r^2)$ increases from zero to one on $[0,1]$. The corresponding rational function has the prescribed modulus, takes value one at zero and has neither zeros nor poles on the closed disk. By the maximum principle applied to the quotient and its reciprocal, it coincides with $F$. Direct substitution gives $H=0$.

For stability define $v$ by the same formula for arbitrary $a$. At $z=e^{is}$ consider the two unit vectors obtained by normalizing
\[
 (F(z),1),\qquad (1+az,1-az)
\]
in $\mathbb C^2$. Write them as $\xi,\eta$. Then $u_s$ and $v_s$ are twice the squared moduli of their first components minus one. The Hermitian matrix $\xi\xi^*-\eta\eta^*$ has trace zero and determinant $-|\det(\xi,\eta)|^2$ by expansion. Its first diagonal entry therefore has absolute value at most $|\det(\xi,\eta)|$. This gives
\[
 |u_s-v_s|^2\le
 \frac{2|R(z)|^2}{(1+|a|^2)(1+|F(z)|^2)}.
\]
Now $R(-z)=-R(z)/F(z)$. Averaging the squared residual at antipodes and using $(1+t)^2\ge4t$ for $t=|F(z)|^2$ gives
\[
 \tfrac12\big(|R(z)|^2+|R(-z)|^2\big)
 \ge\frac{2|R(z)|^2}{1+|F(z)|^2}.
\]
Integration and \eqref{resid} prove the more explicit estimate
\[
 \Def(f)\ge \pi^2(1+|a|^2)\norm{u-v}_2^2 .
\]
The amplitude of $v$ is at most one. In case of equality in this amplitude bound, approximate $v$ by $(1-\varepsilon)v$ in taking the infimum in \eqref{dist}.
\end{proof}

\subsection*{Variation at the pole}
The identity also gives the exact frequency weights for small perturbations. Let $b$ be a real trigonometric polynomial with $b(s+\pi)=-b(s)$. Define $f_\tau$ by $\cos f_\tau(s)=\tanh(\tau b(s)/2)$. For sufficiently small real $\tau$ this gives a profile, since $|f_\tau'|\le|\tau|\norm{b'}_\infty/2$. Then
\begin{equation}\label{expand}
 \Def(f_\tau)=\frac{\pi^2\tau^2}{2}\sum_{j\ge1}(j-1)|\widehat b(j)|^2
 +O_b(\tau^4).
\end{equation}
Indeed $x_s=\tau b(s)$, so $F=\exp(\tau B)$ with $B(z)=\sum_{j\ge1}\widehat b(j)z^j$. The derivative of $H$ at $\tau=0$ is
\[
 \frac{z+w}{z-w}(B(z)-B(w))-B(z)-B(w)
 =2\sum_{j\ge1}\widehat b(j)\sum_{k=1}^{j-1}z^{j-k}w^k .
\]
The series in $\tau$ converges uniformly on the closed bidisk on bounded parameter sets, by the integral formula for the divided difference. Orthogonality gives the quadratic term in \eqref{expand}. The deficit is even in $\tau$ by \eqref{kernel}. Thus the only nonzero directions of zero quadratic cost in this class are first harmonics.

\end{document}